\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp Norm Ratios for Partial Trace with a Normal Off-Diagonal Block},
  pdfauthor={Yiheng Fang}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spec}{spec}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Bl}{\mathcal B}
\newcommand{\cyc}{M_{\mathrm{cyc}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\avg}{\int_{\T}}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\allowdisplaybreaks[2]
\title{Sharp Norm Ratios for Partial Trace with a Normal Off-Diagonal Block}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(C_n\) be the largest ratio of the operator norm of a positive matrix
on \(\C^2\otimes\C^n\) to the norm of its partial trace over \(\C^2\),
assuming that the off-diagonal block is normal. We prove that
\(C_n\le (1+\sqrt2)/2\) and that for \(n=3\) and all \(n\ge28\),
\[
 C_n=\max_{0\le q\le1}
 \frac{(1+q)(1+q^n)}{(1+q^2)(1+q^{n-1})}.
\]
In particular, \(C_3=9/8\). The maximizing parameter is unique, and in
these dimensions every extremizer has scalar partial trace and a cyclic
unitary off-diagonal block up to scaling. We determine the leading
exponential correction to the limiting constant. In every dimension
\(n\ge3\) we also obtain sharp formulas for a fixed spectral radius with
all eigenvalues of equal modulus and for spectra on equally spaced rays.
The proof converts positive completion into a scalar inequality on the
circle. A finite Blaschke product gives an exact nonnegative remainder,
which controls variations of the spectral radii.
\end{abstract}


\section{Introduction}

Let \(Q\) be a qubit and \(S\) an \(n\)-dimensional system. For a state
\(\rho_{QS}\) define the min-entropy of its spectrum by
\(H_{\min}(\rho)=-\log_2\norm{\rho}\), where \(\norm{\cdot}\) denotes
the operator norm. The change in this entropy upon discarding \(Q\) is
\begin{equation}\label{entropy}
 H_{\min}(\rho_S)-H_{\min}(\rho_{QS})
 =\log_2\frac{\norm{\rho_{QS}}}{\norm{\rho_S}},
 \qquad \rho_S=\tr_Q\rho_{QS}.
\end{equation}
We ask how large this increase can be when the off-diagonal block of
\(\rho_{QS}\) in a fixed basis of \(Q\) is normal. Normality here is a
condition in the chosen basis. Homogeneity allows us to work with all
nonzero positive semidefinite matrices
\begin{equation}\label{problem}
 M=\begin{pmatrix}A&N\\N^*&B\end{pmatrix}\ge0,\qquad
 A,B,N\in\C^{n\times n},\qquad NN^*=N^*N.
\end{equation}
The partial trace is \(A+B\). We write
\[
 C_n=\sup_M\frac{\norm M}{\norm{A+B}},
\]
with \(M\) as in \eqref{problem}. If \(A+B=0\), positivity first gives
\(A=B=0\) and then \(N=0\) by the two-by-two principal minors. Thus the
ratio is well defined.

Gumus, Liu, Raouafi, and Tam \cite{Gumus2018} gave counterexamples to
the bound with constant one. Bourin and Lee \cite{BourinLee} obtained
additive eigenvalue bounds. Aouichaoui and Lee
\cite[Theorem~5.1]{AouichaouiLee} used a cyclic unitary of order three
to establish sharpness of an additive radius bound. Sababheh
\cite{Sababheh} determined the optimal additive norm defect for a
prescribed off-diagonal block. For Schatten norms, Lahwate
\cite{Lahwate} proved the bound with constant one for exponents
\(1\le p\le3\). Our objective is the sharp multiplicative bound at
the operator-norm endpoint, including its dependence on \(n\) and its
equality cases.

\subsection{Results}

For \(n\ge2\) put
\begin{equation}\label{fn}
 F_n(q)=\frac{(1+q)(1+q^n)}{(1+q^2)(1+q^{n-1})},\qquad
 \lambda_n=\max_{0\le q\le1} F_n(q).
\end{equation}
Thus \(F_2\equiv1\). We use the constants
\[
 r=\sqrt2-1,\qquad L=\frac{1+\sqrt2}{2}.
\]
To describe equality, let \(U_ne_j=e_{j+1\bmod n}\)
on the standard basis indexed by \(0,\ldots,n-1\). For \(0<q<1\) define
\[
 t_j=q^{2j-n+1},\qquad
 A_j=\frac{q^2+t_j}{(1+q^2)(1+t_j)},\qquad
 A(q)=\operatorname{diag}(A_0,\ldots,A_{n-1}),
\]
and set
\begin{equation}\label{cyc}
 \cyc(n,q)=
 \begin{pmatrix}
 A(q)&\frac{q}{1+q^2}U_n\\[2pt]
 \frac{q}{1+q^2}U_n^*&I-A(q)
 \end{pmatrix}.
\end{equation}
We call two matrices equivalent if one is obtained from the other by
simultaneous unitary conjugation of the blocks and multiplication of
\(N\) by a unimodular scalar, with the adjoint block changed accordingly.
These operations preserve positivity and both norms.

\begin{theorem}\label{main}
For every \(n\ge3\), \(F_n\) has a unique maximizer \(a_n\in(0,1)\),
with \(F_n''(a_n)<0\), and
\[
 \lambda_n\le C_n\le L.
\]
For \(n=3\) and for every \(n\ge28\), \(C_n=\lambda_n\), and the
extremizers are precisely the matrices equivalent to positive multiples
of \(\cyc(n,a_n)\). In particular, \(a_3=2-\sqrt3\) and \(C_3=9/8\).
As \(n\to\infty\),
\begin{equation}\label{asym}
 L-C_n=L(1-r)r^{n-1}+O(n^2r^{2n-4}).
\end{equation}
\end{theorem}

It follows from \eqref{entropy} that the largest increase in min-entropy
is \(\log_2 C_n\) bits. In the dimensions where Theorem~\ref{main}
gives equality, all maximizing states are equivalent to
\(\cyc(n,a_n)/n\). In particular, their marginal on \(S\) is maximally
mixed. The supremum over dimensions of the increase is \(\log_2 L\).

\begin{theorem}\label{restricted}
Let \(n\ge3\).
\begin{enumerate}
\item For \(A+B=I\) and \(N=qU/(1+q^2)\), with \(0<q<1\) fixed
and \(U\) ranging over the unitaries, the maximum of \(\norm M\) is
\(F_n(q)\). The maximizers are precisely the matrices equivalent to
\(\cyc(n,q)\). In particular, the eigenvalues of \(U\) form a regular
\(n\)-gon.
\item With \(A+B\) unrestricted and \(N=cU\) for any prescribed
\(c>0\) and variable unitary \(U\), the maximum ratio is \(\lambda_n\).
\item Let \(2\le k\le n\) and \(\gamma\in\R\). Under the restriction
\[
 \spec N\subseteq \e^{\ii\gamma}
 \bigcup_{j=0}^{k-1}\e^{2\pi\ii j/k}[0,\infty),
\]
the maximum ratio is \(\lambda_k\), with arbitrary radii and
multiplicities allowed.
\end{enumerate}
\end{theorem}

The entire order-three lower-bound family already occurs in
\cite[Proposition~6.1]{Sababheh}. In that example the diagonal sum is
\(K I\) for \(K=t+\sqrt{t^2+4}\), \(t>0\), and the off-diagonal
block is unitary. Its ratio is \(1+1/K-2/K^2=F_3(q)\) under
\(1/K=q/(1+q^2)\), including \(9/8\) at \(K=4\).
Theorem~\ref{main} supplies the matching upper bound and characterizes
all equality cases.

\subsection{Proof strategy}

Section~\ref{sec:lower} reduces the problem to diagonal sum \(I\)
and establishes uniqueness of the scalar maximizer in
Lemma~\ref{unique}. A rank-one
subtraction then gives a variational test for each prescribed normal
block in terms of nonnegative rational functions on the circle
(Section~\ref{sec:test}). Two different uses of this test give the ray
formula and the fixed-radius formula. For the latter, a Blaschke
product with zeros at the spectral parameters yields a bound depending
on their product. Its equality conditions determine first the angles
and then the entire completion (Section~\ref{sec:product}).

A cubic trace identity settles order three in Section~\ref{sec:three}.
For large \(n\), the principal difficulty is that the product involves
each radius once, whereas the scalar test weights the radii unequally.
Section~\ref{sec:loc} uses an analytic function with positive real
part to force every radius into a short interval. Section~\ref{sec:weights}
bounds the difference between the weights and \(1/n\) in terms of
the remainder in the product inequality and the radial and angular
errors. This permits cancellation of the first variation in
Section~\ref{sec:finish}. Section~\ref{sec:open} describes the
remaining open question of whether \(C_n=\lambda_n\) for \(4\le n\le27\).

\section{Normalization and the cyclic lower bound}\label{sec:lower}

Divide \(M\) by \(\norm{A+B}\) and use the same letters for the scaled
blocks. Then \(A+B\le I\). Adding \(I-A-B\) to \(B\) preserves the
off-diagonal block and can only increase the norm. Hence \(C_n\) is
the maximum of \(\norm M\) over the compact class with \(A+B=I\).
We call such a completion normalized. In an eigenbasis of \(N\),
compression to coordinate \(i\) in both blocks gives
\[
 |N_{ii}|^2\le A_{ii}(1-A_{ii})\le\tfrac14.
\]
For upper bounds we can approximate by normalized matrices with
distinct nonzero diagonal entries of \(N\) of modulus below \(1/2\).
Indeed, mix \(M\) with \(I_{2n}/2\) in proportion \(\epsilon\), then
perturb the diagonal entries of the new \(N\) by less than
\(\epsilon/4\). The mixture is bounded below by \(\epsilon I_{2n}/2\).
For a union of prescribed rays, make the perturbations radially,
assigning each zero to an allowed ray.

\begin{lemma}\label{lower}
For \(0<q<1\), the matrix \(\cyc(n,q)\) in \eqref{cyc} is positive semidefinite
and has norm \(F_n(q)\). For \(n\ge3\) its top eigenvalue is simple.
\end{lemma}
\begin{proof}
Put \(b_0=(1+q^2)^{-1}\) and \(a_0=q^2 b_0\).
The cyclic matrix splits into two-dimensional summands, with upper
coordinate \(j+1\bmod n\), lower coordinate \(j\), and coupling
\(qb_0\). For \(j<n-1\) the diagonal entries are
\[
 A_{j+1}=a_0\frac{1+t_j}{1+q^2t_j},\qquad
 1-A_j=b_0\frac{1+q^2t_j}{1+t_j}.
\]
Their product is \(a_0 b_0=(qb_0)^2\). These summands are positive
of rank one with trace \(1+A_{j+1}-A_j<1\). The last summand has
equal diagonal entries \(A_0=1-A_{n-1}\ge1/2\), so is positive and
has norm \(A_0+qb_0=F_n(q)\). The assertion follows from
\[
 F_n(q)-1=\frac{(1-q)(q-q^{n-1})}{(1+q^2)(1+q^{n-1})}.
\]
\end{proof}

\begin{lemma}\label{unique}
For \(n\ge3\) the maximizer \(a_n\) in \eqref{fn} is unique and
\(F_n''(a_n)<0\).
\end{lemma}
\begin{proof}
Both endpoints give one, so every maximum is interior. With
\(\lambda=\lambda_n\), consider the reciprocal polynomial
\[
 P(q)=(1+q)(1+q^n)-\lambda(1+q^2)(1+q^{n-1}).
\]
Each maximizer and its reciprocal are roots of multiplicity at least
two. On the positive axis,
\[
 \frac{P''(q)}{q^{n-2}}
 =-2\lambda q^{2-n}-\lambda(n-1)(n-2)q^{-1}
   +n(n-1)-(\lambda-1)n(n+1)q .
\]
This function has strictly negative second derivative and hence at
most two zeros counting multiplicity. Applying Rolle's theorem twice
more, counting the inherited multiplicities at multiple roots, gives
at most four positive roots of \(P\). Thus the maximizer is unique and
its root exactly double. The denominator of \(F_n\) is positive, which
gives strict negativity of the second derivative there.
\end{proof}

For \(n=3\), writing \(s=2q/(1+q^2)\) gives
\(F_3(q)=(1+s)(1-s/2)\). The optimum \(s=1/2\) yields
\(a_3=2-\sqrt3\) and \(\lambda_3=9/8\).

\section{A scalar test for positive completions}\label{sec:test}

Write \(\T=\{z\in\C:|z|=1\}\). Integrals over \(\T\) use normalized
arc length, with the measure suppressed. We start with the following
completion fact.

\begin{lemma}\label{completion}
Given a Hermitian \(S\) and a square matrix \(C\) of the same size,
there is a positive block matrix with diagonal sum \(S\) and upper
off-diagonal block \(C\) if and only if
\[
 S+zC+\bar z C^*\ge0\qquad(z\in\T).
\]
\end{lemma}
\begin{proof}
Compression by \(\binom I{zI}\) gives necessity. For sufficiency set
\(S'=S+\epsilon I\), \(\epsilon>0\). Every finite block tridiagonal
matrix with diagonal \(S'\), upper diagonal \(C\), and lower diagonal
\(C^*\) is bounded below by \(\epsilon I\), by integration of the
symbol against vector polynomials in \(\bar z\). Eliminating the
blocks from the top gives successive Schur complements
\[
 X_1=S',\qquad X_{j+1}=S'-C^*X_j^{-1}C\ge\epsilon I.
\]
The lower bound follows by minimizing over the preceding coordinates.
Since \(X_2\le X_1\) and inversion reverses order, the sequence
decreases to \(X\ge\epsilon I\) satisfying \(S'-X=C^*X^{-1}C\).
The diagonal blocks \(X,S'-X\) therefore give a positive completion.
Take a convergent subsequence as \(\epsilon\downarrow0\), using
\(0\le X\le S'\).
\end{proof}

In an eigenbasis of \(N\) write
\begin{equation}\label{param}
 N_{ii}=-\frac{\bar p_i}{1+q_i^2},\qquad
 p_i=q_i u_i,\qquad |u_i|=1 .
\end{equation}
For now the \(p_i\) are distinct and \(0<q_i<1\). This parametrizes
the required entries because \(q/(1+q^2)\) increases from \(0\) to
\(1/2\) on \([0,1]\). We use
\begin{align*}
 \tau(t)&=\frac{1-t}{1+t},&
 d(q)&=\tau(q^2),& s(q)&=\frac{2q}{1+q^2},\\
 K_p(z)&=\frac{z+p}{z-p},&
 D(z)&=\prod_{i=1}^n(1-\bar p_i z).
\end{align*}
For \(\lambda>1\) set \(b_\lambda=w_\lambda+v_\lambda\), where
\begin{equation}\label{wv}
 w_\lambda(q)=\frac{d(q)+(\lambda-1)/d(q)}{\lambda},\qquad
 v_\lambda(q)=\frac{(\lambda-1)s(q)}{\lambda d(q)} .
\end{equation}
When \(\lambda\) is fixed we omit it, and subscripts \(i\) denote
evaluation at \(q_i\).

\begin{proposition}[Scalar criterion]\label{test}
All normalized positive completions with the given \(N\) have norm at
most \(\lambda>1\) if and only if
\begin{equation}\label{J}
 J_\lambda=m+\sum_{i=1}^n
 \big(w_i\Re h_i+v_i|h_i|\big)\ge0
\end{equation}
for every \(m\in\R\), \(h_i\in\C\) satisfying
\begin{equation}\label{res}
 R(z)=m+\sum_{i=1}^n\Re\big(h_i K_{p_i}(z)\big)\ge0\qquad(z\in\T).
\end{equation}
\end{proposition}

The mean \(R_0=\avg R\) is \(m+\sum_i\Re h_i\), whereas \(m\) is
the real part of the rational continuation of \(R\) at zero. Indeed
the conjugate kernel on \(\T\) continues as
\((1+\bar p z)/(1-\bar p z)\). The residue at \(p_i\) is \(p_i h_i\).
In particular these representations are unique. Multiplication by
\(|D|^2\) gives real trigonometric polynomials of degree at most \(n\),
and the dimension \(2n+1\) shows that all such polynomials occur
before imposing positivity.

\begin{proof}[Proof of Proposition~\ref{test}]
The normalized completions form a compact set since \(0\le A,B\le I\)
and the constraints are closed. The choice \(A=B=I/2\) is feasible.
The maximum norm over these completions is the largest value of
\(\norm x^2+\norm y^2\) for which some completion dominates
\(\binom xy\binom xy^*\). Indeed, for a given completion use a unit
top eigenvector multiplied by the square root of the top eigenvalue.
Apply Lemma~\ref{completion} to the difference. Its compressed
positivity condition is
\[
 I+zN+\bar z N^*\ \ge\ (x+\bar z y)(x+\bar z y)^* .
\]
The left side is positive definite and diagonal. The rank-one
inequality is therefore equivalent to
\begin{equation}\label{fraction}
 R(z)=1-\sum_i
 \frac{\alpha_i+2\Re(zx_i\bar y_i)}
      {1-s_i\Re(z\bar u_i)}\ge0,\qquad
 \alpha_i=|x_i|^2+|y_i|^2 .
\end{equation}
Every nonnegative trigonometric polynomial of degree at most one has
the numerator form in \eqref{fraction}. For constant term \(\alpha\)
and first coefficient \(\zeta\), the condition \(\alpha\ge2|\zeta|\)
allows two magnitudes with sum of squares \(\alpha\) and product
\(|\zeta|\), followed by a choice of relative phase.

Each fraction is uniquely \(c_i-\Re(h_i K_{p_i})\) with \(c_i\) real.
In fact, at \(z=u_i\e^{\ii\theta}\), multiplication by its denominator
gives
\[
 c_i-d_i\Re h_i-s_i c_i\cos\theta-s_i\Im h_i\sin\theta .
\]
Thus \(\alpha_i=c_i-d_i\Re h_i\), and nonnegativity is equivalent to
\begin{equation}\label{cmin}
 c_i-d_i\Re h_i\ge s_i\sqrt{c_i^2+(\Im h_i)^2}
 \quad\Longleftrightarrow\quad
 c_i\ge c_i^0:=\frac{\Re h_i+s_i|h_i|}{d_i}.
\end{equation}
The difference of the two sides of the first inequality increases
strictly with \(c_i\), since \(s_i<1\) and the square root is
\(1\)-Lipschitz. Substitution of \(c_i^0\) gives equality of the
squares and a nonnegative left side, using \(s_i^2+d_i^2=1\).
With \(m=1-\sum_i c_i\), direct substitution now gives
\begin{equation}\label{slack}
 \lambda-\sum_i\alpha_i
 =\lambda J_\lambda+(\lambda-1)\sum_i(c_i-c_i^0).
\end{equation}
This proves sufficiency.

Conversely, for nonzero \(R\) as in \eqref{res}, the constant
\(C_0=m+\sum_i c_i^0\) is positive, since it is the sum of \(R\)
and the nonnegative fractions formed using \(c_i^0\).
Divide \(m,h_i,c_i^0\) by \(C_0\) and represent the resulting
numerators by vectors as above. These vectors satisfy \eqref{fraction}
and equality in \eqref{cmin}, so the norm bound and \eqref{slack}
give \(J_\lambda\ge0\) by homogeneity. The zero function has all
coefficients zero by uniqueness.
\end{proof}

\subsection{Analytic tests and equally spaced rays}

Define \(F_\infty(q)=(1+q)/(1+q^2)\).
Using \((1+s)/d=(1+q)/(1-q)\) in \eqref{wv} gives, for integers \(k\ge2\),
\begin{align}
 b_\lambda(q)-\tau(q^k)
 &=\frac{(1+q)/(1-q)-\tau(q^k)}{\lambda}
       \big(\lambda-F_k(q)\big),\label{blambda}\\
 \frac{b_\lambda(q)-1}{q}
 &=\frac{2(\lambda-F_\infty(q))}{\lambda(1-q)},\label{binfty}\\
 w_\lambda(q)-v_\lambda(q)
 &=\frac{d(q)+(\lambda-1)\tau(q)}{\lambda}<d(q)
 \qquad(0<q<1).\label{lowerend}
\end{align}
In particular
\begin{equation}\label{finfty}
 L-F_\infty(q)=L\frac{(q-r)^2}{1+q^2},\qquad
 F_\infty(q)-F_n(q)=F_\infty(q)(1-q)\frac{q^{n-1}}{1+q^{n-1}} .
\end{equation}
At \(\lambda=L\) the interval \([w_i-v_i,w_i+v_i]\) contains \(1\).
Hence \(J_L\ge R_0\ge0\), proving \(C_n\le L\) by the approximation in
Section~\ref{sec:lower}.

More generally, if \(W\) is analytic near the closed disk,
\(W(0)=1\), and \(\Re W>0\) there, then
\begin{equation}\label{analytic}
 \avg R\Re W=m+\sum_i\Re(h_i W(p_i))\ge0 .
\end{equation}
Indeed \(K_p=1+2\sum_{j\ge1}p^j z^{-j}\) on \(\T\).
The integral is bounded above by \(J_\lambda\) whenever
\(\left|W(p_i)-w_i\right|\le v_i\) for all \(i\).

\begin{proof}[Proof of Theorem~\ref{restricted}, part 3]
The ray restriction gives \(u_i^k=\omega\) for a common unimodular
\(\omega\). Use \(W_\rho(z)=\tau(\rho\bar\omega z^k)\) for
\(0<\rho<1\) in \eqref{analytic}. Letting \(\rho\uparrow1\) yields
\[
 m+\sum_i\tau(q_i^k)\Re h_i\ge0.
\]
For \(\lambda>1\) with \(\lambda\ge\lambda_k\),
\eqref{blambda} and \eqref{lowerend} give
\[
 w_i-v_i<d_i=\tau(q_i^2)\le\tau(q_i^k)\le w_i+v_i .
\]
Thus \(J_\lambda\ge0\). This proves the upper bound by radial
approximation, taking \(\lambda\downarrow1\) for \(k=2\).
For \(k\ge3\), rotate the off-diagonal block of \(\cyc(k,a_k)\)
to the prescribed rays and extend the blocks on the remaining
coordinates by \(A=I\), \(B=N=0\). This attains \(\lambda_k\).
For \(k=2\) use \(A=I\), \(B=N=0\) throughout.
\end{proof}

\section{The product inequality and the fixed-radius problem}\label{sec:product}

The analytic tests above use the arguments of the points \(p_i\).
We next obtain an inequality in which the points enter through the
product of their moduli. Repetitions are allowed throughout the lemma.

\begin{lemma}[Product inequality with remainder]\label{product}
Let \(0<q_i<1\), let \(R\) satisfy \eqref{res}, and put
\[
 t=\prod_i q_i,\qquad
 \Bl(z)=\prod_i\frac{q_i-\bar u_i z}{1-q_i\bar u_i z},\qquad
 E=m+\tau(t)\sum_i\Re h_i .
\]
Then \(R=\sum_H |H|^2\) for at most two rational functions
\(H=P/D\), \(\deg P\le n\), satisfying \(H=\Bl\bar H\) on \(\T\).
Writing
\begin{equation}\label{decomp}
 H=c_H+\bar c_H\Bl+Y_H,\qquad
 c_H=\frac{\Re H(0)}{1+t}+\ii\frac{\Im H(0)}{1-t},
\end{equation}
we have \(Y_H=\Bl\overline{Y_H}\) on \(\T\), \(Y_H\perp 1,\Bl\)
in \(L^2(\T)\), and
\begin{equation}\label{remainder}
 E=\sum_H\left(4(\Re c_H)^2+\tau(t)\norm{Y_H}_2^2\right)\ge0.
\end{equation}
Equality implies \(R=\beta|1-\Bl|^2\) for some \(\beta\ge0\).
\end{lemma}
\begin{proof}
The product \(\Bl\) is unimodular on \(\T\) and \(\Bl(0)=t\).
The nonnegative trigonometric polynomial \(R|D|^2\) has degree at
most \(n\), even with repeated points. Factor it as \(|P_0|^2\).
For completeness, if its actual degree is \(k>0\), multiplication by
\(z^k\) gives a polynomial of degree \(2k\) with nonzero constant
term. Off-circle zeros occur in reciprocal conjugate pairs, and zeros
on the circle have even multiplicity by nonnegativity. Choosing one
zero from each pair and half of each circle multiplicity gives
\(P_0\) up to a constant. Comparison of roots after multiplication
by \(z^k\) gives proportionality, and the positive factor can be
absorbed in \(P_0\). Constant cases are immediate.

On the space of quotients \(P/D\), \(\deg P\le n\), the map
\(H\mapsto H^\#=\Bl\bar H\) is a conjugate-linear involution, since
\(\Bl=\xi z^n\bar D/D\) on \(\T\) for some \(|\xi|=1\).
For \(H_0=P_0/D\), the two functions
\((H_0+H_0^\#)/2\) and \((H_0-H_0^\#)/(2\ii)\) are fixed by the
involution and their squared moduli sum to \(R\).

Write \(c_H=\alpha+\ii\beta_H\). Then
\[
 H=\alpha(1+\Bl)+\ii\beta_H(1-\Bl)+Y_H .
\]
The choice in \eqref{decomp} gives \(Y_H(0)=0\), and
\(Y_H\overline{\Bl}=\overline{Y_H}\) on \(\T\). Thus \(Y_H\)
is orthogonal to both \(1\) and \(\Bl\). Also \(1+\Bl\) and
\(1-\Bl\) are orthogonal since \(\avg\Bl=t\) is real.
The rational continuation of \(|H|^2\) is \(H^2/\Bl\), so its
contributions to \(R_0\) and to \(m\), respectively, are
\[
 2(1+t)\alpha^2+2(1-t)\beta_H^2+\norm{Y_H}_2^2,\qquad
 \frac{(1+t)^2\alpha^2-(1-t)^2\beta_H^2}{t}.
\]
The description of \(m\) by continuation at zero holds term by term
even for coincident points. Substituting into
\(E=\tau(t)R_0+(1-\tau(t))m\) proves \eqref{remainder}.
If \(E=0\), only the terms \(\ii\beta_H(1-\Bl)\) remain.
\end{proof}

\subsection{The common radius and the angular equality conditions}

Fix \(0<q<1\) and suppose all \(q_i=q\). Set \(\lambda=F_n(q)>1\).
By \eqref{blambda}, \(b_\lambda(q)=\tau(q^n)\). Hence
\begin{equation}\label{same}
 J_\lambda=E+v_\lambda(q)\sum_i(|h_i|-\Re h_i)\ge0.
\end{equation}
The derivation of \eqref{slack} from a top eigenvector works for
each fraction separately, including repeated points. Thus
\(\norm M\le F_n(q)\) in all cases. Lemma~\ref{lower} attains this bound.

Suppose equality holds and use the scaled top eigenvector of
Proposition~\ref{test}. By \eqref{slack} and \eqref{same},
\(c_i=c_i^0\), every \(h_i\) is nonnegative real, and
\(R=\beta|1-\Bl|^2\). If \(\beta=0\), the residue at each distinct
point gives \(\sum_{i:p_i=p}h_i=0\), forcing all \(h_i=0\). Then
\(R=1\) by \(c_i=c_i^0=0\), a contradiction. Thus \(\beta>0\).
The continuation \(\beta(2-\Bl-1/\Bl)\) has a pole of order equal to
the multiplicity of each zero of \(\Bl\), whereas \eqref{res} has
at most simple poles there. All points must therefore be distinct,
and comparison of residues gives
\begin{equation}\label{positive}
 h_i=-\frac{\beta}{p_i\Bl'(p_i)}>0 .
\end{equation}

Write \(u_i=\e^{\ii\theta_i}\) in circular order. Differentiating the
factor at \(p_i\) gives a positive real contribution to
\(-p_i\Bl'(p_i)\) from that factor. Each other factor contributes
\(q(1-\e^{\ii x})/(1-q^2\e^{\ii x})\), with \(x=\theta_i-\theta_j\).
Hence \eqref{positive} implies
\[
 S_i:=\sum_{j\ne i}\phi(\theta_i-\theta_j)\in2\pi\mathbb Z ,
\]
where \(\phi\) is the periodic extension of
\[
 \phi(x)=\frac{x-\pi}{2}-\arg(1-q^2\e^{\ii x}),\qquad 0<x<2\pi ,
\]
with the principal argument.
We have
\[
 \phi'(x)=\frac{1-q^4}{2|1-q^2\e^{\ii x}|^2}>0,\qquad
 \phi(2\pi-x)=-\phi(x).
\]
In passing to the next point around the circle, the terms involving
all common indices increase, since their arguments stay in the same
continuity intervals. The change in the mutual term exceeds \(-\pi\)
because \(-\pi/2<\phi<\pi/2\). Thus the multiples of \(2\pi\) in
the circular list \(S_i\) cannot decrease. They coincide and sum to
zero by antisymmetry.

A regular polygon also has all \(S_i=0\). Lift the two ordered lists
of angles to an interval of length \(2\pi\), aligning the first
angles. At an index of maximal displacement from the regular list,
every difference with the other angles has increased weakly, and
its sign has stayed fixed. Strict increase of \(\phi\) on each
continuity interval and equality of the two sums force every
displacement to equal the maximal one. This proves regularity.

\subsection{Determination of the diagonal blocks}

Rotate so that \(u_i^n=1\) for all \(i\). Now
\(\Bl=(q^n-z^n)/(1-q^n z^n)\), so the residues in \eqref{positive}
give equal \(h_i\). The normalization \(m+\sum_i c_i^0=1\)
determines \(\beta\) uniquely, since the left side scales linearly
with \(\beta\) and is positive for \(\beta>0\) by the proof of
Proposition~\ref{test}. At \(z=u_i\e^{\ii\theta}\) the numerators
in \eqref{fraction} are \(s_i c_i^0(1-\cos\theta)\) by
\eqref{cmin}. It follows that \(x_i=-\bar u_i y_i\) and all
\(|y_i|\) are equal and nonzero. A diagonal unitary conjugation makes
all \(y_i\) positive, thus fixing both vectors.

Let \(M'=M-\binom xy\binom xy^*\ge0\). For \(z^n=-1\) we have
\(\Bl(z)=1\) and \(R(z)=0\). Equality in the compressed rank-one
inequality gives a null vector of the compression,
\[
 v(z)=(I+zN+\bar zN^*)^{-1}(x+\bar z y).
\]
By positivity \(M'\binom{v(z)}{zv(z)}=0\). Its first block equation
determines \(Av(z)\) from \(N,x,y,z\).
To see that these vectors span \(\C^n\), discard nonzero row and
column factors from their array of entries. With \(w=z\bar u_i\),
the resulting entries are
\begin{align*}
 \frac{1-w}{|1-qw|^2}
 &=\frac{1}{1+q}\sum_{j\ge0}q^j(w^{-j}-w^{j+1})\\
 &=\frac{\sum_{j=0}^{n-1}(q^j+q^{n-1-j})w^{-j}}
          {(1+q)(1+q^n)} ,
\end{align*}
where the last equality uses \(w^n=-1\). This factors the array as
two invertible Vandermonde matrices, on the \(u_i\) and the \(z^{-1}\),
with a positive diagonal between them. Hence \(A\), and therefore
\(B\), is unique in these coordinates. The cyclic example has this
spectrum after rotation and diagonalization and attains equality.
This proves part 1 of Theorem~\ref{restricted}.

For part 2, normalization gives coefficient \(c/\norm{A+B}\le1/2\).
Part 1 applies below \(1/2\), and mixing the normalized matrix with
\(I_{2n}/2\) gives the boundary case by continuity. Conversely,
multiply \(\cyc(n,a_n)\) by \(c(1+a_n^2)/a_n\) to attain \(\lambda_n\)
with the prescribed coefficient. This completes the proof of
Theorem~\ref{restricted}.

\section{Order three via a cubic trace identity}\label{sec:three}

\begin{proposition}\label{orderthree}
For \(n=3\), every normalized completion satisfies \(\norm M\le9/8\).
Equality implies that \(M\) is equivalent to \(\cyc(3,2-\sqrt3)\).
\end{proposition}
\begin{proof}
Set \(X=2M-I_{2n}\), \(H=2A-I\), \(Z=2N\). Then
\[
 X=\begin{pmatrix}H&Z\\Z^*&-H\end{pmatrix},\qquad
 \tr X=0,\qquad
 \tr X^3=3\tr\big(H(ZZ^*-Z^*Z)\big)=0 .
\]
The cubic identity follows by cyclically grouping terms with two
off-diagonal factors. The eigenvalues of \(X\) are at least \(-1\)
and at most \(2L-1=\sqrt2\).

Let \(n=3\), and suppose \(s=\lambda_{\max}(X)\ge5/4\). Minimize
the sum of cubes of five numbers bounded below by \(-1\) whose sum
is \(-s\). The feasible set is compact. Among minimizers choose one
having the largest possible number \(k\) of entries equal to \(-1\).
Varying any two interior entries in opposite directions shows that
their squares agree. A pair of opposite signs could be replaced by
\((-1,1)\) without changing either sum, contrary to the choice of
\(k\). Two equal strictly negative interior entries cannot minimize,
since adding and subtracting a small common increment strictly
decreases their sum of cubes. Thus all remaining entries equal
\((k-s)/(5-k)\), with \(k=2,3,4\). Indeed \(k\le1\) would give at
least two strictly negative interior entries, and \(k=5\) is infeasible.

It follows that \(\tr X^3\) is bounded below by the minimum over these
three indices of
\[
 s^3-k+\frac{(k-s)^3}{(5-k)^2}.
\]
For \(k=2,3\) this expression increases strictly on \([5/4,\sqrt2]\)
since \(s>(k-s)/(5-k)\). At \(5/4\) the value for \(k=2\) is zero
and that for \(k=3\) is positive. For \(k=4\) the expression exceeds
\(-4+(4-\sqrt2)^3>0\). Thus \(s=5/4\), proving the upper bound.

At equality the five remaining eigenvalues minimize the sum of cubes,
and the maximal number of boundary entries is two. There can be no
opposite interior pair in any minimizer. Replacing such a pair by
\((-1,1)\) would produce a minimizer with an interior entry \(1\).
The equal-squares condition would force all its interior entries to
be \(1\), inconsistent with the sum \(-5/4\). Hence the five entries
are \(-1,-1,1/4,1/4,1/4\), and \(M\) has eigenvalues
\(9/8,5/8,5/8,5/8,0,0\).

For a unit top eigenvector \(\binom xy\) this spectrum gives
\[
 M^2-\tfrac58 M=\tfrac9{16}\binom xy\binom xy^* .
\]
Subtracting the diagonal blocks and reading the off-diagonal block,
respectively, yields
\[
 H_0:=A-\tfrac12 I=\tfrac34(xx^*-yy^*),\qquad
 [H_0,N]+\tfrac38 N=\tfrac9{16}xy^* .
\]
Choose a unit \(z\perp x,y\). The upper diagonal equation gives
\(\norm{N^*z}^2=1/16=\norm{Nz}^2\) by normality. The commutator
equation and its adjoint show that \(Nz,N^*z\) are eigenvectors of
\(H_0\) for \(-3/8,3/8\), respectively. Since \(H_0z=0\),
\(\tr H_0=0\) and \(\norm x^2=\norm y^2=1/2\). Comparing
\(\tr H_0^2=2(3/8)^2\) with
\((9/16)(1/2-2|x^*y|^2)\) gives \(x^*y=0\).
Consequently \(H_0^2=(9/32)(xx^*+yy^*)\). Adding the two diagonal
equations gives \(NN^*=I/16\). The fixed-radius classification
in Theorem~\ref{restricted} applies with \(q=2-\sqrt3\).
\end{proof}

\section{Localization of the spectral radii}\label{sec:loc}

For the rest of the large-dimensional proof fix
\[
 n\ge28,\qquad \lambda=\lambda_n,\quad a=a_n,\quad
 T=a^n,\qquad U_0=(0.415)^n .
\]
Suppose a normalized completion has \(\norm M\ge\lambda\).
We will show that every \(q_i=a\). First we prove the following
localization statement, which also excludes the endpoints in
\eqref{param}.

\begin{proposition}\label{loc}
Under these assumptions, \(0<|N_{ii}|<1/2\) in an eigenbasis of \(N\),
and \(|q_i-a|\le0.04/n\) for every \(i\).
\end{proposition}

\subsection{The residual at zero and at the boundary}

If \(|N_{ii}|=1/2\), the coordinate pair has both diagonal entries
\(1/2\) and a null vector with both components nonzero. Positivity
annihilates this vector in the full matrix. Since \(N\) is diagonal,
all other entries in column \(i\) of \(A,B\) vanish. The pair splits
off with norm one. Replacing its off-diagonal entry by zero preserves
the norm of \(M\), since \(\lambda>1\). It therefore suffices to
exclude zero entries after these replacements.

Allow \(0\le q_i<1\), with \(u_i=1\) at zero, and allow repetitions.
Form \(R\) as in \eqref{fraction} from a top eigenvector scaled to
squared norm \(\norm M\). Then \(R\ge0\). For positive radii write
the fractions as in \eqref{cmin} and put \(g_i=q_i h_i\). At zero
put \(g_i=-\bar x_i y_i\). We obtain
\begin{align}
 R(z)&=R_0+2\Re\sum_i\frac{g_i u_i}{z-p_i},\nonumber\\
 J&=R_0+\sum_i\left(\frac{w_i-1}{q_i}\Re g_i+
                    \frac{v_i}{q_i}|g_i|\right)\le0.\label{gtest}
\end{align}
The two quotients at zero are \(0\) and \(2(\lambda-1)/\lambda\)
by continuity. Indeed, the analogue of \eqref{slack} is
\[
 \lambda-\norm M-\lambda J
 =(\lambda-1)\left(
 \sum_{q_i>0}(c_i-c_i^0)+
 \sum_{q_i=0}(\alpha_i-2|x_i y_i|)\right)\ge0 .
\]
Some \(g_i\ne0\), since otherwise all fractions would be constant,
each equal to \(\alpha_i\), and \(\norm M\le1\).

For \(W\) as in \eqref{analytic}, expansion on the circle gives
\begin{equation}\label{zeroanalytic}
 0\le\avg R\Re W
 =R_0+\sum_i\Re\left(g_i\frac{W(p_i)-1}{q_i}\right)
\end{equation}
with \(W'(0)\) at zero. Thus a single such \(W\) satisfying
\begin{equation}\label{strict}
 |W(p_i)-w_i|<v_i\quad(q_i>0),\qquad
 |W'(0)|<2(\lambda-1)/\lambda\quad\text{if some }q_i=0
\end{equation}
would give \(\avg R\Re W<J\le0\), a contradiction.

\subsection{Uniform scalar estimates}

All terminating decimals in estimates denote exact rationals. We use
\(U_0\le2.03\cdot10^{-11}\) and the fact that \(n^j U_0\) decreases
for \(0\le j\le10\), since \((29/28)^{10}(0.415)<1\).
This also bounds quantities obtained by taking square roots.
For numerical comparisons involving \(r\) one may use
\(1.41421<\sqrt2<1.41422\).

Comparison at \(r\) in \eqref{finfty} gives
\[
 L-\lambda\le L(1-r)r^{n-1}<2(0.415)^{n-1},\qquad
 |a-r|\le2(0.415)^{(n-1)/2}.
\]
Thus \(1.206<\lambda<1.208\) and \(0.414<a<0.415\).
On \([0.41,0.42]\) the first identity in \eqref{finfty} gives
\(-F_\infty''>1.8\), using \(|q-r|<0.01\) and bounds \(1,4\)
on the first two derivatives of \(1/(1+q^2)\). The derivative of
the second difference in \eqref{finfty} at \(a\) has magnitude at
most \(10n(0.415)^{n-2}\), since \(F_\infty(q)(1-q)\) and its
derivative have magnitude at most \(4\) there. Stationarity gives
\begin{equation}\label{aclose}
 |a-r|\le10n(0.415)^{n-2}<0.0001/n,\qquad
 0.41420<a<0.41424 .
\end{equation}

Write \(I_c=\{i:|q_i-a|\le0.04/n\}\) and call these indices close.
Their radii lie in \([0.412,0.416]\). For any product of \(k\le n\)
close radii, allowing repetitions, we have
\begin{equation}\label{ratios}
 0.905\le \prod_{j=1}^k(q_{i_j}/a)\le1.104 .
\end{equation}
Indeed, the logarithm has magnitude at most \(0.04/0.412<0.098\).
For example, for \(0\le x<26\) and \(P_{24}(x)=\sum_{j=0}^{24}x^j/j!\),
\[
 P_{24}(x)\le \e^x\le P_{24}(x)+\frac{x^{25}}{25!(1-x/26)} .
\]
Also \(w_i<0.86\) on \(I_c\), since \(0.70<d_i<0.72\).
On \([0.41,0.42]\) we have
\[
 b''(q)=\frac{1}{\lambda}
 \left(\frac{-4(1-3q^2)}{(1+q^2)^3}
       +\frac{4(\lambda-1)}{(1-q)^3}\right)>2 ,
\]
as follows by bounding both terms below at \(0.41\).
By \eqref{blambda}, \(b(q)-\tau(q^n)\ge0\) with equality at \(a\).
Thus \(b(a)=\tau(T)\), \(b'(a)=-2nT/(a(1+T)^2)\), and
\begin{equation}\label{bconvex}
 b(q)\ge\tau(T)-6nT|q-a|+(q-a)^2
 \qquad(0.41\le q\le0.42).
\end{equation}

\subsection{Angular information before localization}

Rescale \(R,g_i,J\) by a common positive factor so that
\(\sum_i|g_i|=1\). Write \(\mu_i=|g_i|\), \(g_i=\mu_i\eta_i\),
\(|\eta_i|=1\), using \(\eta_i=1\) if \(\mu_i=0\). Put
\(\kappa_i=\Re\eta_i\). Then
\[
 J=R_0+\sum_i\mu_i\left(
 \frac{1+\kappa_i}{2}\frac{b(q_i)-1}{q_i}
 +\frac{1-\kappa_i}{2}\frac{1-w_i+v_i}{q_i}\right).
\]
We first bound the two quotients. By \eqref{binfty} and
\eqref{finfty},
\[
 \frac{b(q)-1}{q}\ge(q-r)^2-6U_0 .
\]
For \(q\le0.5\) use \((1-q)(1+q^2)\le1\) and
\(4L(1-r)/(\lambda r)<6\). For \(q\ge0.5\) use
\((L-\lambda)/L\le(1-r)r^{n-1}<0.01(q-r)^2/(1+q^2)\).
Also \eqref{lowerend} gives
\[
 \frac{1-w(q)+v(q)}q\ge
 (1-1/\lambda)\frac2{1+q}>\frac16>0.3(q-r)^2+0.05 .
\]
Consequently \eqref{gtest} implies
\begin{equation}\label{coarse}
 R_0+0.3\sum_i\mu_i(q_i-r)^2+
 0.025\sum_i\mu_i(1-\kappa_i)\le6U_0 .
\end{equation}
By \eqref{aclose} the mass outside \(I_c\) is at most
\(20U_0n^2/0.039^2<0.00021\).

\begin{lemma}\label{angular}
With this scaling,
\[
 \mu_i\le1/16\quad(i\in I_c),\qquad
 \left|\sum_{i\in I_c}\mu_i u_i^j\right|<0.003\quad(1\le j\le5).
\]
\end{lemma}
\begin{proof}
The coefficient of \(z^{-j}\) in \eqref{gtest} has magnitude at
most \(R_0\) by nonnegativity. Hence, with \(0^0=1\),
\[
 \left|\sum_i\mu_i\eta_i q_i^{j-1}u_i^j\right|\le R_0\qquad(j\ge1).
\]
For \(k=j-1\) from \(0\) to \(15\), division by \(r^k\) gives
\(\left|\sum_{i\in I_c}\mu_i u_i^{k+1}\right|\le e_k\), where
\begin{align*}
 e_k={}&\frac{210U_0}{0.414^k}
 +0.00021\left(\frac{0.46}{0.414}\right)^k
 +10000U_0\left(\frac{0.73}{0.414}\right)^k\\
 &\quad+3k\sqrt{20U_0}+0.00011 .
\end{align*}
Indeed, divide the discarded indices into \(q_i\le0.46\),
\(0.46<q_i\le0.73\), and \(q_i>0.73\). By \eqref{coarse} the
respective masses are at most \(0.00021\), \(20U_0/0.045^2\),
and \(20U_0/0.315^2\). The last bound combines with \(R_0\le6U_0\)
in the first term. On \(I_c\), \((q_i/r)^k<1.11\) and
\(|(q_i/r)^k-1|\le3k|q_i-r|\) by the mean value theorem.
Cauchy--Schwarz and \eqref{coarse} give the radial error
\(3k\sqrt{20U_0}\) and the phase error
\(1.11\sqrt{480U_0}<0.00011\), using
\(|1-\eta_i|^2=2(1-\kappa_i)\).

Summing the geometric series with \(\sqrt{20U_0}<0.0000202\) gives
\(\sum_{k=0}^{15}e_k<0.025\), and \(e_k<0.003\) for \(0\le k\le4\).
Form the matrix with columns
\(\sqrt{\mu_i}(1,u_i,\ldots,u_i^{16})^{\mathsf T}\), \(i\in I_c\).
Its product with its adjoint has absolute row sums bounded by
\(1+2\sum_k e_k<1.05\). Each squared column norm is therefore
\(17\mu_i\le1.05\), proving the claim.
\end{proof}

\subsection{A positive-real-part function excluding distant radii}

\begin{proof}[Proof of Proposition~\ref{loc}]
Suppose some index lies outside \(I_c\). Form a Blaschke product
\(B_0\) with the close points as zeros, counted with their indices,
and fill the remaining places up to degree \(n-1\) with zeros at \(a\).
Choose \(B_0(0)=t_0>0\). Set
\[
 g(z)=0.52\,\frac{t_0-B_0(z)}{1-t_0 B_0(z)},\qquad
 W(z)=\frac{1-g(z)}{1+g(z)}.
\]
Then \(g(0)=0\), \(|g|\le0.52\) on the closed disk, and \(W\) is
analytic with positive real part there and in a neighborhood of it.
At a close point \(W(p_i)=\tau(0.52t_0)\), and \eqref{ratios} gives
\[
 0.52t_0\ge0.52(0.905)a^{n-1}>1.104T\ge q_i^n .
\]
Thus \(W(p_i)<b(q_i)\) by \eqref{blambda}, while
\(W(p_i)>0.86>w_i-v_i\) since \(t_0\le(0.416)^{n-1}\).

At any other positive radius we will show \(b(q_i)>1\) and
\begin{equation}\label{gbound}
 |g(p_i)|<\frac{b(q_i)-1}{b(q_i)+1}.
\end{equation}
Indeed, \(w^2-v^2=(d^2+\lambda^2-1)/\lambda^2\le1\), so \(w-v\le1/b\).
The map \(\tau\) sends the open disk in \eqref{gbound} to the disk
with real diameter \((1/b,b)\), contained in \(|W-w|<v\).
This will give \eqref{strict} at the positive radii.

For \(i\notin I_c\), write \(q=q_i\). Then \(|q-r|\ge0.039/n\).
Since \(2(0.415)^{n-1}<0.001(0.039/n)^2\),
\eqref{binfty} and \eqref{finfty} give
\[
 \frac{b(q)-1}{2}\ge\frac{0.99q(q-r)^2}{(1-q)(1+q^2)}.
\]
Applying \(x\mapsto x/(1+x)\), we see that the right side of
\eqref{gbound} exceeds \(0.0014q/n^2\) for \(0<q\le0.42\).
For \(q\ge0.42\) it exceeds \(D_*(q)/(1+D_*(q))\), where
\[
 D_*(q)=\frac{0.99q(q-0.415)^2}{(1-q)(1+q^2)}
\]
is increasing on this interval.

On \(|z|=x\) each Blaschke factor of \(B_0\) has modulus at most
\(M_*(x)=(x+0.416)/(1+0.416x)\), by maximizing over the relative
angle. Hence
\begin{equation}\label{grough}
 |g(z)|\le0.522\big((0.416)^{n-1}+|B_0(z)|\big)
 \le0.53 M_*(x)^{n-1}\quad(x\ge0.42),
\end{equation}
where the first inequality holds on the whole disk. The second uses
\(0.522(1+(0.416/M_*(0.42))^{27})<0.53\).
The table gives rational numbers \(c\) satisfying
\(0.53 M_*(h)^{27}<c<D_*(l)/(1+D_*(l))\) by substitution.
It proves \eqref{gbound} on \([0.45,1)\).
\[
\begin{array}{ccc@{\qquad\qquad}ccc}
 l&h&c&l&h&c\\ \hline
 0.45&0.50&0.00031&0.80&0.85&0.088\\
 0.50&0.60&0.002&0.85&0.90&0.165\\
 0.60&0.70&0.011&0.90&0.95&0.30\\
 0.70&0.80&0.045&0.95&1&0.54
\end{array}
\]

To sharpen \eqref{grough} at \(x=0.42,0.45\), consider a close zero
of radius \(y\) and put \(\theta=\arg z-\arg p_i\), \(s=1+\cos\theta\).
The squared modulus of its factor divided by
\(((x+y)/(1+xy))^2\) is
\[
 \frac{1-As}{1-Bs},\qquad A=\frac{2xy}{(x+y)^2},\qquad
 B=\frac{2xy}{(1+xy)^2}.
\]
The bounds \(0.412\le y\le0.416\) give \(A\ge l>h\ge B\) for
the choices in the table.
\[
\begin{array}{c|ccc}
 x&l&h&c_x\\ \hline
 0.42&0.499&0.255&0.28\\
 0.45&0.49&0.27&0.20
\end{array}
\]
Expanding the logarithms shows that the difference of \(\log M_*(x)\)
and the log modulus of the factor is at least
\(\sum_{j=1}^5(l^j-h^j)s^j/(2j)\).
The Laurent coefficients of \((1+\cos\theta)^j\) are nonnegative,
sum to \(2^j\), and have constant term \(2^{-j}\binom{2j}{j}\).
The mass of \(I_c\) exceeds \(0.999\), so Lemma~\ref{angular} bounds
the \(\mu_i\)-weighted sum of these differences below by
\[
 \sum_{j=1}^5\frac{l^j-h^j}{2j}
 \left(0.999\,2^{-j}\binom{2j}{j}-0.003\cdot2^j\right)>c_x .
\]
Each difference is nonnegative, so \(\mu_i\le1/16\) makes the
unweighted sum at least \(16c_x\). The remaining factors have
modulus at most \(M_*(x)\). We conclude that
\begin{align*}
 \max_{|z|=x}|g(z)|
 &\le0.522\left((0.416)^{n-1}+\e^{-16c_x}M_*(x)^{n-1}\right)\\
 &<\begin{cases}
 0.0013x/n^2,&x=0.42,\\
 0.00001,&x=0.45 .
 \end{cases}
\end{align*}
For the last comparisons substitute \(n=28\) and replace
\(\e^{16c_x}\) by its lower bound \(P_{24}(16c_x)\).
They persist since \((29/28)^2 M_*(x)<1\) for both \(x\).

Apply the maximum modulus principle to \(g(z)/z\) on the smaller
disk and to \(g\) on the larger one. As
\(D_*(0.42)/(1+D_*(0.42))>0.000015\), these bounds prove
\eqref{gbound} throughout the remaining range. Moreover
\[
 |W'(0)|=2|g'(0)|\le2(0.0013)/n^2<2(\lambda-1)/\lambda .
\]
This completes \eqref{strict}, contradicting \eqref{zeroanalytic}.
Every index is close, including any index of zero weight. The
boundary replacements would have produced zero radii, so none
were needed.
\end{proof}

\section{Control of the weights}\label{sec:weights}

By Proposition~\ref{loc} all \(q_i\) are positive. Return to
\(h_i=g_i/q_i\), \(m=R_0-\sum_i\Re h_i\), and the quantities
\(t,\Bl,E\) of Lemma~\ref{product}. Rescale the residual and its
coefficients anew so that \(\sum_i|h_i|=1\). In this section put
\begin{align*}
 m_i&=|h_i|,&
 P&=\sum_i(m_i-\Re h_i),&
 X&=\sqrt{E/T},\\
 \delta&=\max_i|q_i-a|,&
 \sigma^2&=\sum_i m_i(q_i-a)^2,&
 \nu_j&=\sum_i m_i u_i^j .
\end{align*}
Here \(J=J_\lambda\le0\) by \eqref{gtest} and homogeneity.
For every real \(u\) we have the identity
\begin{equation}\label{splitj}
 J=m+u(1-P)+\sum_i m_i(b(q_i)-u)
       +\sum_i(u-w_i)(m_i-\Re h_i).
\end{equation}
Taking \(u=1\), using \(w_i<0.86\) and \eqref{bconvex}, gives
\begin{equation}\label{rough}
 R_0+0.1P+0.999\sigma^2
 \le 2T+9000n^2T^2\le2.001T .
\end{equation}
Indeed, \(\sum_i m_i|q_i-a|\le\sigma\) and
\(6nT\sigma\le0.001\sigma^2+9000n^2T^2\).
Combining \eqref{rough} with \(0.905\le t/T\le1.104\) from
\eqref{ratios} gives
\begin{align}
 0\le E&=R_0-\frac{2t}{1+t}(1-P)\le0.193T,\label{eupper}\\
 \sigma&\le\sqrt{2.01U_0}<0.000007,\qquad
 \sqrt P\le\sqrt{20.01U_0}<0.000021 .\nonumber
\end{align}
For the upper bound in \eqref{eupper} use
\(2.001-2(0.905)(1-20.01U_0)/(1+2U_0)<0.193\).

\subsection{A lower bound for each weight}

\begin{lemma}\label{minmass}
The matrix \(V_{ki}=\sqrt{m_i}u_i^k\), \(0\le k<n\), \(1\le i\le n\),
satisfies \(\norm{VV^*-I}<0.96\). In particular,
\begin{equation}\label{mass}
 m_i\ge0.04/n,\qquad \delta\le5\sqrt n\,\sigma .
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{decomp} and set
\(C=\sum_H|c_H|^2\), \(D_Y=\sum_H\norm{Y_H}_2^2\).
Orthogonality and \eqref{remainder} imply
\[
 2(1-t)C\le R_0,\qquad D_Y\le E/\tau(t),
 \qquad C\le1.001T,\quad D_Y\le0.194T .
\]
Define an analytic function
\[
 Q=\sum_H\big(\bar c_H^{\,2}\Bl+2\bar c_H Y_H\big).
\]
Since \(Y_H/\Bl=\overline{Y_H}\) on \(\T\), expansion gives
\[
 R=\sum_H H^2/\Bl=2C+Q+\bar Q+\sum_H |Y_H|^2.
\]
Write \(Q_j,B_j\) for the Taylor coefficients of \(Q,\Bl\),
respectively. The coefficients of \(z^{-j}\) in this expansion and
in \eqref{res} yield
\begin{equation}\label{mom}
 \sum_i h_i p_i^j=\overline{Q_j}+\epsilon_j,\qquad
 |\epsilon_j|\le D_Y\quad(j\ge1).
\end{equation}
As \(Y_H\perp\Bl\), Cauchy--Schwarz gives
\[
 \norm Q_2^2\le C^2+4CD_Y\le(1.35T)^2 .
\]
For \(1\le j<n\), divide \eqref{mom} by \(a^j\) to obtain
\begin{equation}\label{numom}
 \left|\nu_j-a^{n-j}\frac{\overline{Q_j}+\epsilon_j}{T}\right|
 \le3n\sigma+2\sqrt P .
\end{equation}
Indeed \(|(q_i/a)^j-1|\le3n|q_i-a|\) by the mean value theorem
and \eqref{ratios}. First replace the radial factors by \(1\),
then use \(\sum_i|h_i-m_i|\le\sqrt{2P}\), since
\(|h_i-m_i|^2=2m_i(m_i-\Re h_i)\).

The diagonal of \(VV^*-I\) vanishes. Its lower diagonals have
values \(\nu_j\) and lengths \(n-j\), and its upper diagonals
are the complex conjugates. By the row sum bound, the errors in
\eqref{numom} contribute at most \(n(3n\sigma+2\sqrt P)<0.02\)
in operator norm. Here one uses the bounds in terms of \(U_0\)
in \eqref{eupper} and the decrease of \(n^2\sqrt{U_0}\).

For the main terms on the strict lower triangle, put \(k=n-j\).
By Parseval, \(\sum_j |Q_j|^2\le(1.35T)^2\). Thus the Frobenius
norm of this triangle is bounded by
\begin{align*}
 1.35\sup_{k\ge1}\sqrt{k}\,a^k+
 0.194\left(\sum_{k\ge1} k a^{2k}\right)^{1/2}
 &\le1.35(0.415)+0.194\frac{0.415}{1-(0.415)^2}\\
 &<0.66 ,
\end{align*}
since \(\sqrt{k}\,a^k\) decreases. The two triangles have disjoint
support. Hence \(\norm{VV^*-I}<\sqrt2(0.66)+0.02<0.96\).
The same bound holds for \(V^*V-I\) by equality of the spectra.
Its diagonal entries are \(nm_i-1\), proving the first assertion
in \eqref{mass}. The second follows by retaining a term with
\(|q_i-a|=\delta\) in \(\sigma^2\).
\end{proof}

In particular \(V\) has smallest singular value at least \(1/5\).
This excludes both zero weights and repeated phases.

\subsection{Deviation from uniform weights}

For the comparison with the unweighted product \(t\), a uniform
lower bound on the weights alone is insufficient. We need an error
estimate that vanishes with \(E,P,\sigma\). Set
\begin{gather*}
 D_0=X+n^3\sigma+n^2\sqrt P,\\
 Y_0=\left(\sum_{j=1}^{n-1}|B_j|^2\right)^{1/2},\qquad
 Z=2\sum_{j=1}^{n-1}(n-j)|\nu_j| .
\end{gather*}

\begin{lemma}\label{uniform}
In the notation above,
\begin{equation}\label{Z}
 \sum_i|nm_i-1|\le Z\le50D_0 .
\end{equation}
\end{lemma}
\begin{proof}
The sum of absolute diagonal entries of \(V^*V-I\) is at most its
trace norm by spectral decomposition. This norm equals the trace
norm of \(VV^*-I\). Each diagonal shift of length \(n-j\) has
trace norm \(n-j\), giving the first inequality.

By \eqref{eupper}, \(X<0.44\), so
\(D_Y\le1.001TX^2\) by \eqref{remainder} and
\(2\sqrt{CD_Y}+D_Y\le2.5TX\). The formula for \(Q\),
Cauchy--Schwarz, and \eqref{numom} give
\begin{equation}\label{smallmom}
 |\nu_j|\le a^{n-j}(1.001|B_j|+2.5X)+3n\sigma+2\sqrt P
 \qquad(1\le j<n).
\end{equation}
Consequently
\begin{equation}\label{ZY}
 Z\le1.21Y_0+7D_0 .
\end{equation}
Indeed the Cauchy--Schwarz factor for \(B_j\) is bounded by
\[
 2\left(\sum_{k\ge1}k^2a^{2k}\right)^{1/2}
 =\frac{2a\sqrt{1+a^2}}{(1-a^2)^{3/2}}<1.20 ,
\]
while \(5\sum_{k\ge1}k a^k<7\) and \(2\sum_{j=1}^{n-1}(n-j)<n^2\).

To control \(Y_0\) in turn, set \(S_j=\sum_i u_i^j\).
The first inequality of \eqref{Z} gives \(|S_j-n\nu_j|\le Z\)
at every order. We first extend moment control to \(j\ge n\)
away from multiples of \(n\). Let \(r_j=(\sqrt{m_i}u_i^j)_i\)
be row vectors for all \(j\ge0\), and put \(e=r_n-\nu_n r_0\).
The zeroth entry of \(eV^*\) vanishes, and entry \(k\) for
\(1\le k<n\) equals \(\nu_{n-k}-\nu_n\bar\nu_k\). Thus
\(\norm{eV^*}_2\le2\sum_{k=1}^{n-1}|\nu_k|\le Z\), giving
\(\norm e_2\le5Z\) by Lemma~\ref{minmass}. Multiplying its coordinates
by \(u_i^j\) and taking the product with \(r_0^*\) gives
\(|\nu_{n+j}-\nu_n\nu_j|\le5Z\). Since \(|\nu_n|\le1\), iteration
from \(|\nu_l|\le Z/2\) gives
\[
 |\nu_{kn+l}|\le(1/2+5k)Z\qquad(1\le l<n,\ k\ge0).
\]
In particular \(|S_j|\le7jZ\) for \(j\ge n\) with \(n\nmid j\).

Replace all radii in \(\Bl\) by \(a\), keeping the phases. Each
factor has radial derivative of modulus at most
\(2/(1-0.416)^2<6\) on \(\T\). Telescoping the unimodular factors
therefore costs at most \(6n\delta\) in \(L^2\). The resulting
product equals \(\xi z^n\overline{D_a}/D_a\), \(|\xi|=1\), where
\[
 D_a=\prod_i(1-a\bar u_i z)=\exp G,\qquad
 G=-\sum_{j\ge1}a^j\overline{S_j}z^j/j .
\]
This series converges absolutely. Let \(G_0\) retain only terms
with \(n\mid j\). Then \(\xi z^n\exp(\overline{G_0}-G_0)\) has
only multiples of \(n\) as frequencies. Project onto degrees
\(1,\ldots,n-1\). Using \(|\e^{\ii x}-\e^{\ii y}|\le|x-y|\)
for real \(x,y\) and applying Parseval to
\(\overline{G-G_0}-(G-G_0)\) gives
\begin{equation}\label{proj}
 Y_0\le6n\delta+
 \left(2\sum_{\substack{j\ge1\\n\nmid j}}
 \frac{a^{2j}|S_j|^2}{j^2}\right)^{1/2}.
\end{equation}
The tail \(j\ge n\) in \eqref{proj} contributes at most
\(7\sqrt2\,TZ/\sqrt{1-a^2}\le0.001Z\). This estimate is proportional
to \(Z\) even when the low moments vanish.

For \(j<n\), use \(|S_j|\le Z+n|\nu_j|\) and \eqref{smallmom}.
The terms involving \(a^{n-j}\) acquire the factor \(a^j a^{n-j}=T\).
The triangle inequality, \(\sqrt{2\sum_{j\ge1}a^{2j}}<0.646\),
and \(\sum_{j\ge1}j^{-2}\le2\) give
\begin{align}
 Y_0&\le6n\delta+0.647Z+2nT(1.001Y_0+2.5X)\nonumber\\
    &\qquad+0.646n(3n\sigma+2\sqrt P)\nonumber\\
 &\le0.647Z+0.001Y_0+2D_0 .\label{YZ}
\end{align}
For the last inequality use \(6n\delta\le30 n^{3/2}\sigma\),
\(30/n^{3/2}+3(0.646)/n<2\), and \(2.002nT<0.001\).
Combining \eqref{ZY} and \eqref{YZ} yields
\[
 (0.999-1.21\cdot0.647)Z
 \le(7\cdot0.999+2\cdot1.21)D_0 ,
\]
which proves \eqref{Z}.
\end{proof}

\section{The sharp bound, equality, and asymptotics}\label{sec:finish}

\subsection{Comparison with the product of the radii}

\begin{proposition}\label{large}
For \(n\ge28\) any normalized completion of norm at least
\(\lambda_n\) is equivalent to \(\cyc(n,a_n)\).
\end{proposition}
\begin{proof}
Continue with the notation of Section~\ref{sec:weights}. To compare
the weighted sum in \eqref{splitj} with the product in
Lemma~\ref{product}, put \(x_i=\log(q_i/a)\) and \(f(s)=\tau(T\e^s)\),
using natural logarithms. Then \(|x_i|\le3\delta\) and
\(\tau(t)=f(\sum_i x_i)\). We claim
\begin{equation}\label{btaylor}
 b(q_i)\ge f(0)+f'(0)n x_i+0.9(q_i-a)^2 .
\end{equation}
In fact \(b''>2\) on the interval of interest, \(b(a)=f(0)\),
and \(b'(a)=nf'(0)/a\). The second derivative of the logarithm gives
\[
 |x_i-(q_i-a)/a|\le3(q_i-a)^2 .
\]
Since \(|f'(0)|\le2T\), replacing the linear term in \(q_i-a\)
costs at most \(6nT(q_i-a)^2\), with \(6nT<0.1\).
This proves \eqref{btaylor}.

Between zero and \(\sum_i x_i\) we have
\(|f''(s)|\le2T\e^s\le3T\) by \eqref{ratios}. Thus
\begin{align*}
 \sum_i m_i b(q_i)-\tau(t)
 &\ge0.9\sigma^2+f'(0)\sum_i(nm_i-1)x_i
          -\tfrac32 T\left(\sum_i x_i\right)^2\\
 &\ge0.9\sigma^2-6T\delta Z-14n^2T\delta^2
\end{align*}
by Lemma~\ref{uniform}. Taking \(u=\tau(t)\) in \eqref{splitj}
gives \(m+u(1-P)=E\) and \(u-w_i>0.1\), since \(t\le1.104T\)
and \(w_i<0.86\). Applying \eqref{mass} and \eqref{Z} yields
\begin{align*}
 J\ge{}&E+0.1P+0.9\sigma^2-350n^3T\sigma^2\\
       &-1500\sqrt n\,T\sigma(X+n^3\sigma+n^2\sqrt P).
\end{align*}
Since \(X=\sqrt{E/T}\), completing squares gives
\begin{align*}
 1500\sqrt n\,T\sigma X
 &\le E/2+1125000\,nT\sigma^2,\\
 1500n^{5/2}T\sigma\sqrt P
 &\le0.05P+11250000\,n^5T^2\sigma^2 .
\end{align*}
The total loss in the coefficient of \(\sigma^2\) is at most
\[
 1125000\,nU_0+11250000\,n^5U_0^2+
 1500\,n^{7/2}U_0+350\,n^3U_0<0.1 .
\]
Indeed, each term decreases with \(n\), and at \(28\) the sum is
less than \(0.005\) using \(U_0\le2.03\cdot10^{-11}\) and
\(\sqrt{28}<6\). We have proved
\[
 0\ge J\ge E/2+0.05P+0.8\sigma^2 .
\]
Hence \(\sigma=0\). By \eqref{mass} every \(q_i=a\), and
Theorem~\ref{restricted} gives the norm \(\lambda_n\) and the
asserted classification.
\end{proof}

\subsection{Removal of the normalization}

Let \(n=3\) or \(n\ge28\). Lemma~\ref{lower} and
Propositions~\ref{orderthree} and~\ref{large} give \(C_n=\lambda_n\).
For an arbitrary extremizer divide by \(\norm{A+B}\) and add the
positive slack to the lower block as in Section~\ref{sec:lower}.
The norm cannot increase strictly. Thus in cyclic coordinates the
matrix before the addition has the form
\[
 0\le M_d=M_c-\operatorname{diag}(0,D_s),\qquad
 D_s\ge0,\qquad \norm{M_d}=\norm{M_c},
\]
where \(M_c=\cyc(n,a_n)\).
For \(\binom xy\in\ker M_c\), positivity gives \(0\le-y^*D_s y\),
so \(D_s y=0\). Each rank-one pair indexed by \(0\le j<n-1\)
in Lemma~\ref{lower} has nonzero off-diagonal entry. Its null vector
has lower component a nonzero multiple of \(e_j\), giving
\(D_s e_j=0\).

Now take a unit top eigenvector \(\binom xy\) of \(M_d\). Its
quadratic form for \(M_c\) is \(\norm{M_c}+y^*D_s y\), so
\(D_s y=0\) and the vector also maximizes \(M_c\). Only the last
cyclic pair has an eigenvalue greater than one. Its top eigenvector
has lower component a nonzero multiple of \(e_{n-1}\), giving
\(D_s e_{n-1}=0\). Thus \(D_s=0\), as required.

\subsection{The leading correction to the limiting constant}

Put \(H_n=F_\infty-F_n\). The second identity in \eqref{finfty}
gives \(F_n'(r)=-H_n'(r)=O(nr^{n-2})\) and, uniformly on
\([0.41,0.42]\),
\[
 \sup |H_n''|=O\big(n^2(0.42)^{n-3}\big)=o(1).
\]
Indeed, for \(y=q^{n-1}\) the second derivative of \(y/(1+y)\)
is \(y''/(1+y)^2-2(y')^2/(1+y)^3\), and the other factor
\(F_\infty(q)(1-q)\) and its first two derivatives are bounded
on that interval. Hence \(F_n''\le-1\) there for all sufficiently
large \(n\), by the estimate for \(F_\infty''\) in
Section~\ref{sec:loc}. Since \(F_n'(a_n)=0\), the mean value
theorem between \(a_n\) and \(r\) gives
\[
 |a_n-r|=O(nr^{n-2}),\qquad
 F_n(a_n)-F_n(r)=O(n^2r^{2n-4}),
\]
where the second estimate follows by Taylor expansion at \(a_n\)
with uniformly bounded second derivative. Consequently
\[
 L-C_n=H_n(r)+O(n^2r^{2n-4})
      =L(1-r)r^{n-1}+O(n^2r^{2n-4}).
\]
This proves \eqref{asym} and completes Theorem~\ref{main}.

\section{Discussion and open problems}\label{sec:open}

The unrestricted formula \(C_n=\lambda_n\) remains open for
\(4\le n\le27\). Proposition~\ref{test} and the approximation of
Section~\ref{sec:lower} give an equivalent question in each of these
dimensions. For every choice of distinct nonzero \(p_i\) in the open
unit disk, does \eqref{res} imply \eqref{J} at \(\lambda=\lambda_n\)?
A strict counterexample would require unequal radii. Its spectrum
would also have to lie outside every rotated union of \(k\) equally
spaced rays for \(2\le k\le n\), by Theorem~\ref{restricted} and
\(\lambda_k\le\lambda_n\). The latter inequality follows from
\eqref{finfty}, since \(F_k(q)\) increases with \(k\) for \(0<q<1\).

The cubic argument exploits the five eigenvalues remaining after
the largest is fixed. The large-dimensional argument instead uses
the small size of \(a_n^n\) to control the discrepancy between
weighted and unweighted radial variations. An estimate of that
discrepancy valid without the smallness assumptions of
Sections~\ref{sec:loc}--\ref{sec:finish} could address the intermediate
dimensions. Even if the value is established there, classification
also requires control of equality for repeated points and boundary
radii.

\bibliographystyle{unsrt}
\bibliography{refs}
\end{document}